\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={A catalogue of 186 unforced non-self-dual central zeros in CM division towers, with exact proofs},pdfauthor={Jannik Wappler}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\OO}{\mathcal O}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\e}{\mathrm e}
\newcommand{\re}{\operatorname{Re}}
\begin{document}
\begin{center}
{\LARGE\bfseries A catalogue of 186 unforced non-self-dual\\[3pt]
central zeros in CM division towers,\\[3pt] with exact proofs\par}
\medskip
{\large Jannik Wappler\par}
\medskip
\begin{minipage}{.91\linewidth}\small\itshape
OpenAI Codex carried out the computations, proof development and writing under
the author's direction. A different AI system independently audited the catalogue,
proofs, examples and database comparison. The work has yet to receive human expert review.
\end{minipage}
\end{center}
\begin{abstract}
We determine central vanishing for 5,634 first-level division characters of four
CM elliptic curves at split primes through 97. Exactly 186 labels give zeros,
representing 146 distinct primitive Hecke inputs in 54 orbits. We certify each
zero by bounding every conjugate of an integral sum of division values.
Of the 146 inputs, 26 match forms of analytic rank one in the LMFDB and 120 fall
outside the computed range of the tables used here. We give points of infinite
order for the three smallest orbits and examine the concentration of zeros
in the left half of the root-number circle.
\end{abstract}

\section{What is counted}
A nonreal root number restricts the phase of a central value while allowing it
to be nonzero. We ask how often the value vanishes anyway. We count the
individual Hecke factors, so that each character, its dual and any repeated
occurrence on another curve can be tracked separately.

Let $w=4$ or $6$, $t=\exp(2\pi i/w)$, $K=\Q(t)$ and $\OO=\Z[t]$.
Take $y^2=x^3-d^2x$ with $d=1,2,34$ for $w=4$, and $y^2=x^3+1$ for
$w=6$. Write $\psi$ for the CM character with arithmetic Frobenius
convention. At each good split prime $5\le\ell\le97$ we take the characters
$\chi$ of $(\OO/\ell)^\times$ of order 2 through 12 that are nontrivial
on the diagonal. The series studied is the primitive series of
$\rho=\bar\psi\,(\chi\circ\psi)$.

\begin{theorem}\label{main}
Exactly 186 of these 5,634 labels satisfy $L(\rho,1)=0$. They give 146 of
4,962 distinct primitive inputs and 54 of 1,167 orbits under the powers
and duality in Section~\ref{labels}. Every root number is nonreal.
Every zero has an integral-sum certificate. The other central values have
absolute value greater than $0.00429$.
\end{theorem}

\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Curve & Gaussian $d=1$ & $d=2$ & $d=34$ & Eisenstein & Total\\
\midrule
Labels&1,412&1,412&1,356&1,454&5,634\\
Zeros&58&44&22&62&186\\
\bottomrule
\end{tabular}
\end{center}
The two computations also give $|L'(\rho,1)|>0.8784$ at every zero.
We record numerical order one throughout. No apparent double zero occurs.
The theorem concerns vanishing and makes no assertion about algebraic ranks.

\newpage
\section{Division labels and primitive conductors}\label{labels}
Put $D=|\operatorname{disc}K|$ and $\delta=i\sqrt D$. Both rings are
principal. With the CM action on differentials given by our embedding,
the CM Frobenius theorem \cite[Ch.~II]{sil} gives
$\psi((\alpha))=\epsilon(\alpha)\alpha$ on good ideals.
The factor $\epsilon$ is a unit. The following choices specify it completely.

For the Gaussian curve with $d=1$, choose $\epsilon\alpha\equiv1\bmod(1+i)^3$.
Indeed $(i,1-i)$ doubles to $(0,0)$ and generates this kernel as a CM module.
The four units map bijectively to the units modulo $(1+i)^3$. For $d=2,34$
multiply the primary choice by the quadratic character of the norm of
discriminant $8,136$, respectively, by quadratic twisting. For the Eisenstein
curve choose $\epsilon\alpha\equiv1\bmod 2\delta$. All 2-torsion is rational
over $K$, and $(0,1)$ generates the $\delta$-kernel. The six units map
bijectively to the unit groups of orders three and two together.
Prescribing a generator congruent to 1 at all auxiliary factors and arbitrary
units at the two primes over $\ell$ proves surjectivity of the division
representation by the Chinese remainder theorem.

Write $m=\ell-1$ and let $g$ be the least positive primitive root modulo
$\ell$. Order the factors by $t\mapsto g^{m/w},g^{-m/w}$. The pair
$0\le A,B<m$ specifies
\[
 \chi(g^u,g^v)=\exp(2\pi i(Au+Bv)/m),\qquad
 o=\operatorname{ord}\chi=m/\gcd(m,A,B).
\]
Require $A+B\not\equiv0\bmod m$. Conjugating the coefficients and reindexing
by field conjugation gives the dual $(-B,-A)$. This explains the exclusion
and why even a quadratic division character can give a non-self-dual factor.

Since $\chi(t)=t^{A-B}$, the finite part of $\rho$ is
\[
 \rho((\alpha))=\bar\alpha\,\xi(\alpha),\qquad
 \xi=\chi\,\epsilon^e,\qquad e=A-B-1\bmod w.
\]
In particular $\xi(u)=u$ on units. The conductor $(f)$ is the product of
the split primes with nonzero exponent, each once, and the following factor.
Use the primitive character, restoring Euler factors where ramification cancels.
\begin{center}
\begin{tabular}{lll}
\toprule
Ring & Condition & Auxiliary generator up to a unit\\
\midrule
Gaussian & $e=0$ or $2$ & $1$ or $2$, respectively\\
Gaussian & $e$ odd & $(1+i)^3,4,68$ for $d=1,2,34$\\
Eisenstein & all & $2^{[3\nmid e]}\delta^{[2\nmid e]}$\\
\bottomrule
\end{tabular}
\end{center}
For odd $x+iy$ the Gaussian primary multiplier squares to $(-1)^y$.
It distinguishes $-1$ from 1 modulo the cube. The norm character modulo 8
factors through 4 on elements and detects $-1+2i\equiv1\bmod(1+i)^3$
of norm 5. The symbol at 17 is nontrivial at both split factors. The two
Eisenstein unit quotients give the last row directly.

Even $e$ erases the Gaussian twist. Remove these repeats, keeping $d=1$.
The active local characters distinguish all remaining inputs, including
the extra support at 17 when $d=34$ and $\ell\ne17$. Group by duality and
$(A,B)\mapsto(jA,jB)$ for $j\in(\Z/m)^\times$, $j\equiv1\bmod w$.
These operations preserve vanishing by the next section.

\newpage
\section{An integral-sum certificate}
We give one argument for both CM fields, extending the division-value
calculation for the eight two-sided zeros at $d=34,\ell=61$ in \cite{old}.
Write $M=f\bar f$, $f=f_0+t f_1$ and
$n=M/\gcd(f_0,f_1)$. For an allowed power $j$, let $\rho_j$ have finite
part $\xi^j$. The conductor stays fixed since $j$ fixes the units and is
coprime to $m$.

\begin{lemma}\label{test}
If $n^2 w\sqrt M\,|L(\rho_j,1)|<1$ for every allowed $j$, then
$L(\rho,1)=0$.
\end{lemma}
\begin{proof}
Use the auxiliary curve $y^2=x^3-x$ or $y^2=x^3-1$, respectively, with
differential $dx/(2y)$, coordinates $(\wp,\wp'/2)$ and period lattice
$\Lambda=\Omega\OO$. The primitive real period is the integral from 1 to
infinity of $dx/\sqrt{x^3-x}$ or $dx/\sqrt{x^3-1}$, greater than 2 by
comparison with $x^{-3/2}$. Conjugation preserves $\Lambda$, so
$\bar\Omega/\Omega$ is a unit. Up to unit rotation the direction of $\Omega$
is real or tilted by $\pi/w$. In the latter case a unit multiple of $1+i$
or $\delta$, respectively, brings it to the real axis. The real period is
at most $\sqrt3|\Omega|$, hence $|\Omega|>1$.

Set $Z(z)=\zeta_\Lambda(z)-\pi\bar z/\operatorname{area}(\Lambda)$.
For $z\notin\Lambda$ this is the value at $s=1$ of
$\sum_{\omega\in\Lambda}\overline{z+\omega}/|z+\omega|^{2s}$.
Indeed, starting at $\re s>3/2$, subtract for each $\omega\ne0$
\[
 |\omega|^{-2s}\big(\bar\omega+(1-s)\bar z-s z\bar\omega/\omega\big).
\]
The remainder is locally $O(|\omega|^{-2\re s-1})$. Unit symmetry kills
the first and third terms. Disk counting with perimeter error gives residue
$\pi/\operatorname{area}(\Lambda)$ for the lattice norm sum at 1.
The remainder including the origin term gives the Weierstrass zeta series.
Thus $Z$ is odd and periodic. Grouping generators by residues gives
\[
 \sum_{a\bmod f}^{*}\xi(a)Z(\Omega a/f)=wfL(\rho,1)/\Omega.
\]
Let $Q$ have parameter $\Omega/f$ and $P=[a]Q$ for a unit modulo $f$.
Clearing the two coordinates of $1/f$ gives exact additive order $n$.
For $1\le k\le n-2$, the zeta addition law gives
$Z((k+1)P)-Z(kP)-Z(P)=s_k(P)$, the slope through $P,kP$ with tangent
at $k=1$. Summing gives $nZ(P)=-\sum_k s_k(P)$.
Stopping at the exact order avoids a vertical chord.

At every finite place $v$, nonzero $n$-torsion $R$ satisfies
$v(x(R))\ge-2v(n)$. For nonintegral $x$, the parameter $u=-x/y$ has
$v(u)=-v(x)/2>0$ and $[n]u=nu+O(u^2)$ with integral coefficients cannot
vanish if $v(u)>v(n)$. Since $s_k^2=x(P)+x(kP)+x((k+1)P)$, each $ns_k$
is integral. Thus the following expression is an algebraic integer.
\[
 \beta=n^2wfL(\rho,1)/\Omega=-\sum_a^*\xi(a)\sum_{k=1}^{n-2}n s_k([a]Q).
\]
Each automorphism fixing $K$ sends $Q$ to $[b]Q$ for a unit modulo $f$
and acts on $\mu_m$ by an allowed $j$. Reindexing multiplies the integer
for $\rho_j$ by a root of unity. Complex conjugation covers the remaining
embeddings. The hypothesis gives absolute norm less than one, so $\beta=0$.
\end{proof}

\newpage
\section{Computation and verification}
Write $N=DM$, $h=2\pi/\sqrt N$, $a_k=\sum_{\mathrm N\mathfrak a=k}\rho(\mathfrak a)$
and $\Theta(v)=\sum_{k\ge1}a_k\e^{-hkv}$. With the positive additive character,
\[
 \Theta(v)=Wv^{-2}\overline{\Theta(1/v)},\qquad
 W=-\frac1f\sum_{a\bmod f}\xi(a)\exp\big(2\pi i\Tr_{K/\Q}(a/(f\delta))\big).
\]
To see the sign, sum over all generators and divide by $w$. Under
$\re(z\bar y)$ the dual of $f\OO$ has $\bar y=2b/(f\delta)$.
The negative-exponent Fourier transform of $\bar z\e^{-\pi c|z|^2}$ is
$-i\bar y c^{-2}\e^{-\pi|y|^2/c}$. Poisson summation on the residue
classes gives the displayed Gauss sum times $\bar\xi(b)$ by primitivity.
Substitute $c=2v/\sqrt N$ and covolume $\sqrt D M/2$. Applying the
functional equation twice gives $|W|=1$.

Define $E_1(x)=\int_x^\infty \e^{-u}du/u$ and
\[
 U(v)=\sum_{k\ge1}\frac{a_k}k\e^{-hkv},\qquad
 J(v)=\sum_{k\ge1}\frac{a_k}k E_1(hkv).
\]
Split the Mellin integral for $\Gamma(s)h^{-s}L(\rho,s)$ at $T$.
Reflection below $T$ and integration by parts of the logarithmic weight give
\begin{align*}
 L(\rho,1)&=U(T)+W\overline{U(1/T)},\\
 L'(\rho,1)&=J(T)-W\overline{J(1/T)}+(\log(hT)+\gamma)L(\rho,1).
\end{align*}

\paragraph{Two implementations.}
The first uses 168-bit Arb arithmetic \cite{arb}, local Gauss sums combined
by the Chinese remainder theorem, and one generator $x+ty$ per ideal in
the sector $x>0,y\ge0$. It takes $T=1$ and cutoff $H=\lceil70/h\rceil$.
The second uses 176 bits, prime ideal Euler recurrences and
$W=T^2\Theta(T)/\overline{\Theta(1/T)}$ with denominator bounded away
from zero. It takes $T=9/8$ and $H=\lceil110T/h\rceil$.
Both use $|a_k|\le\sqrt{k}\,\tau(k)\le2k$. With $q=\e^{-h/T}$ and
$b=2q^{H+1}/(1-q)$, each omitted half of $U,J$ costs at most $b$ since
$E_1(x)\le\e^{-x}$ for $x\ge1$. Each theta tail costs at most
$b(H+1+q/(1-q))$.

\begin{proof}[Proof of Theorem~\ref{main}]
Enumerate $(A,B)$ in the indicated square, checking the result independently
by enumerating reduced pairs of fractions of denominator $o$. The two
computations give overlapping enclosures for $W$ and $L$ on every label,
with $\Im W$ excluding zero. In particular the series differs from its
dual, whose root number is $\bar W$. Exactly 186 enclosures meet zero.
For each, the maximum in Lemma~\ref{test} over both computations and all
required powers is below $2.38\cdot10^{-17}$. All remaining enclosures
give the stated lower bound. Removing 40 repeated zero labels and grouping
the remaining 146 gives 54 orbits. The ancillary tables and verifier
specify the finite calculation in full.
\end{proof}

For example, level 129 with $(\ell,A,B)=(43,7,0)$ has $M=n=43$,
$W\simeq-0.976184+0.216946i$ and $L'(\rho,1)\simeq0.873173-0.095857i$.
The only required powered label is itself since the values of $\xi$ lie in $K$.

\newpage
\section{Comparison with classical modular forms}
The phenomenon is known. Best et al.\ \cite[Section~9.4]{best} used exact modular
symbols to prove central vanishing for the non-self-dual forms of apparent
analytic rank one in their computation. They obtained upper bounds by
interval arithmetic. They also treated the unique non-self-dual orbit of
analytic rank two in that dataset, \texttt{1154.2.e.a}, using a genus-two
Jacobian. Its level is absent here. Thus a numerical rank entry must be
distinguished from the proof already available for forms in their study.

Our contribution is a uniform division-sum proof for a specified family,
the scale of the enumeration, and the organization by division characters,
including the repeated primitive inputs. We make no priority claim.

\subsection*{Matching the 146 primitive zeros}
The theta series of $\rho$ is a weight-two CM newform of level $N$ and
nebentypus $\chi_K\,\xi|_{\Z}$, where $\chi_K$ is the quadratic character
of $K$ \cite{miyake}. The coefficient action fixing $K$ powers
the finite character. Complex conjugation adds duality. Distinct inputs in
such an orbit give distinct forms, since induction identifies only a
character and its field conjugate, and the latter has opposite infinity
type. Thus the orbit size gives the degree used in matching.

We compared level, CM discriminant, nebentypus order, degree and traces
of $a_q$ for $q=2,3,5,7$ against the LMFDB tables \cite{lmfdb}. For
the two candidates \texttt{2628.2.be.c} and \texttt{2628.2.be.d} all four
traces vanish. The trace at 13 is $-12$ for our orbit and the former
candidate, and $+12$ for the latter. These tests select unique entries
within the supplied tables. They rely on database coverage and metadata,
and do not constitute a general Sturm bound.

\begin{center}
\begin{tabular}{lrlrlr}
\toprule
LMFDB label & Size & LMFDB label & Size & LMFDB label & Size\\
\midrule
\texttt{129.2.h.a}&2&\texttt{549.2.s.a}&2&\texttt{1548.2.k.a}&2\\
\texttt{228.2.p.a}&2&\texttt{676.2.l.a}&4&\texttt{2196.2.f.b}&2\\
\texttt{237.2.h.a}&2&\texttt{804.2.o.a}&2&\texttt{2628.2.be.c}&2\\
\texttt{244.2.p.a}&4&\texttt{1088.2.o.h}&2&&\\
\bottomrule
\end{tabular}
\end{center}

These eleven entries account for 26 inputs. All have recorded analytic
rank one. Our certificates independently prove the central zeros. The
other 120 inputs in 43 orbits fall outside the computed range of the
snapshot. Of these, 82 have $N>10{,}000$, beyond $Nk^2\le40{,}000$
at weight $k=2$. The remaining 38 have $1{,}000<N\le10{,}000$ and lie
outside the coverage for nontrivial characters with newspace dimension
at most 100 \cite[Table~10.1.1]{best}. The dimension cutoff applies to
the newspace, not to the individual orbit. No inference about prior
discovery follows from absence in this snapshot.

At the earlier example $d=34,\ell=61$ the eight two-sided labels of
\cite{old} are accompanied by $(5,0),(25,0),(0,35),(0,55)$.
All twelve recur for each Gaussian twist because $e$ is even.
This illustrates why the distinction between labels and primitive inputs
matters even at a single prime.

\newpage
\section{Points for the three smallest orbits}
The three smallest levels among the zero orbits all come from
$K=\Q(\sqrt{-3})$. Choose the member $(A,B)=((\ell-1)/6,0)$ in
each case. We give points on $E_b:y^2=x^3+b$ over $K$ and identify their
pullbacks on $E_1$. Throughout the tables $(a,c)$ denotes $a+ct$,
where $t^2=t-1$.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$N$&$\ell$&$A$&$b$&$x$&$y$\\
\midrule
129&43&7&$(-240,-384)$&$(-4,4)$&$(-20,24)$\\
228&19&3&$(3,21)$&$(1,1)$&$(3,3)$\\
237&79&13&$(624,-816)$&$(4,4)$&$(-24,12)$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{The character of the point.}
Take $u^6=b$ and $\kappa(\sigma)=\sigma(u)/u$. The map
$\phi:E_1\longrightarrow E_b$ scales coordinates by $u^2,u^3$.
A CM unit $z$ acts by $z^{-2},z^{-3}$, hence
$\sigma\phi=\phi[\kappa(\sigma)^{-1}]$ and
$\bar\psi_b=\bar\psi\kappa$. For a displayed point $P$ this gives
\[
 \sigma(\phi^{-1}P)=[\kappa(\sigma)]\phi^{-1}P.
\]
It remains to identify $\kappa$ with $\chi\circ\psi$ on Frobenius elements.

By Kummer theory the desired order-six character corresponds to a class
in $K^\times/K^{\times6}$. It is unramified outside $2,3,\ell$, so
valuations elsewhere are divisible by six. Since $\OO$ is principal,
the $6^5$ exponent vectors on $t,2,\delta,\pi,\bar\pi$ exhaust the
possibilities, where $\pi$ is the primary generator at the first split
place. The unique survivors are as follows.
\begin{center}
\begin{tabular}{rlll}
\toprule
$\ell$ & $\pi$ & Exponents in the indicated order & Test primes through\\
\midrule
43 & $(7,-6)$ & $(0,4,3,1,0)$ & 31\\
19 & $(3,2)$ & $(2,0,3,1,0)$ & 31\\
79 & $(3,-10)$ & $(2,4,3,1,0)$ & 19\\
\bottomrule
\end{tabular}
\end{center}
At each split prime of norm $q\ne\ell$ in this range compare
$b^{(q-1)/6}$ with the reduction of $\chi$ on its primary generator.
These are the two arithmetic Frobenius values. Exhaustion and uniqueness
identify the class, so $K(u)$ lies in the division field and the pullback
has the required character.

\paragraph{Infinite order.}
Substitution in $\Z[t]$ verifies the coordinates. At split primes of good
reduction over $q\ge7$ the kernel is torsion-free by the formal logarithm
over $q\Z_q$. For the first two curves the group orders at selected places
over $7,13$ are $(13,19)$ and $(13,16)$, respectively. For the third
the orders over $7,13,19,31$ are $(9,21,27,43)$. Each list has gcd one.
The supplementary checks also drop one residue characteristic at a time
using further places. Thus the points have infinite order. We do not
determine a Mordell--Weil basis.

\newpage
\section{Two patterns in the catalogue}
\subsection*{Root numbers and the first term}
Among primitive zeros, $126/146$ have $\re W<0$, compared with
$2{,}198/4{,}816$ among nonzeros. Write $U=U(1)$ and $t_1=\e^{-h}$.
At a zero with $U\ne0$ the central formula forces
\[
 W=-U/\bar U,\qquad \re W=-\cos(2\arg U).
\]
In particular $|U-t_1|<t_1/\sqrt2$ suffices for $\re W<0$ by the
tangents to the disk centered at $t_1$. As $N$ increases, exponential
damping weakens and higher terms can turn the sum farther from the
positive real axis.

For comparison we compute the fraction with $\re(-U/\bar U)<0$ over
\emph{all} inputs in each bin, including nonzeros. The last column is the
median of $|U-t_1|/t_1$ there. The first two percentages use the actual
root numbers separately on zeros and nonzeros.
\begin{center}\small
\begin{tabular}{lrrrrrr}
\toprule
Level $N$ & Zeros & Left & Nonzeros & Left & All, via $U$ & Median\\
\midrule
$(0,1000]$&18&88.9\%&318&33.3\%&99.4\%&0.292\\
$(1000,10000]$&46&100.0\%&754&42.4\%&97.8\%&0.362\\
$(10000,60000]$&42&85.7\%&858&43.8\%&85.8\%&0.572\\
$(60000,200000]$&36&72.2\%&950&48.8\%&82.4\%&0.608\\
$(200000,\infty)$&4&50.0\%&1936&48.1\%&73.7\%&0.775\\
\bottomrule
\end{tabular}
\end{center}
This numerical diagnostic captures the broad direction of the bias.
It assumes that the phases of $U$ across a bin are informative about
those at its zeros. The identity itself holds only at zeros, and the
last bin contains just four. Linked inputs preclude a simple independent
binomial interpretation.

\subsection*{The missing orders}
Orders $5,7,9,11$ contribute respectively $24,16,69,24$ orbits and
no zeros. For $o$ coprime to $w$, the powers fixing $K$ already give
$\varphi(o)$ members by the Chinese remainder theorem. At $o=9,w=6$
there are three powers modulo 9 fixing $K$. Duality doubles this odd
orbit since it commutes with powering and has no fixed points here.
The observed sizes are $4,8$ at order 5, $6,12$ at orders 7 and 9,
and $10,20$ at order 11. Moreover $m/o$ is even for odd $o$, so
$A,B$ are even and $e$ is odd. The auxiliary conductor cannot disappear.

Across the whole catalogue there are 37 zero orbits among 412 of size
two, 16 among 558 of size four, none among 43 of size six, one among
88 of size eight and none among the remaining 66. Large orbits impose
several linked small-value conditions, and larger conductors tighten
the sufficient bound in Lemma~\ref{test}. These are heuristic reasons
to look for fewer zeros. The bound is one-sided and the conjugates are
dependent. Neither observation proves an exclusion law.

\newpage
\appendix
\section{Reproducing the catalogue}
The supplement is self-contained apart from Python 3.10 or later and
\texttt{python-flint} 0.9.0. Run the following in the directory containing
the scripts with assertions enabled.
\begin{verbatim}
python -B verify.py quick
python -B verify.py full 6
\end{verbatim}
The optional final integer specifies the worker count. Quick mode
recomputes representatives at primes 43 and 61 with their required
powers, a nonzero control at 5, and the point certificates. Full mode
rebuilds the two streams in temporary storage and compares the resulting
tables with the supplied ones. It also checks the database matches,
prints the descriptive statistics and checks the points. The two
point-search programs can be run separately as \texttt{point\_a.py}
and \texttt{point\_b.py}.

\paragraph{Reading the tables.}
In \texttt{catalogue.csv} the key is $w,d,\ell,A,B$ with a placeholder
$d=1$ for $w=6$. The fields \texttt{f0,f1} give the conductor generator.
The columns \texttt{Nf}, \texttt{analytic\_N} and \texttt{torsion\_order}
give $M,N,n$. The primitive and orbit keys identify representatives.
The pairs headed $W,L,D$ record rectangular enclosures for the root
number, central value and, at zeros, first derivative. The certificate
lists the powered keys. The final column bounds the maximum test quantity
in Lemma~\ref{test}.

The file \texttt{stats.csv} records counts by curve, split prime, order,
support and root-number quadrant where these are well-defined for the
counting unit. The file \texttt{lmfdb\_crossmatch.csv} gives a row per
primitive zero, including unmatched cases. Two accompanying extracts
from the LMFDB preserve the comparison sample. The matching routine
isolates integral traces with ball arithmetic. The phase diagnostic uses
ordinary numerical truncation and plays no role in the certificates.

\paragraph{Acknowledgements.}
The author thanks the LMFDB contributors for making their computations
available. OpenAI Codex assisted with the mathematical arguments, programs
and exposition. An independent AI audit checked the bookkeeping, rederived
the certificate, recomputed a sample of 24 orbits, and checked the points,
database comparison and descriptive statistics.

\end{document}